\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor,needspace}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hyperfootnotes=false,
pdfauthor={Ziming Wang},pdftitle={The span of singular matrices in real matrix spaces},
pdfsubject={Dimension bounds and rigidity for transitive matrix spaces}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\V}{\mathcal V}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathbb H}
\newcommand{\OO}{\mathbb O}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\corank}{\operatorname{corank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\mathsf T}
\newcommand{\PP}{\mathbb P}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sph}{\mathbb S}
\newcommand{\cK}{\mathcal K}
\newcommand{\cF}{\mathcal F}
\newcommand{\cD}{\mathcal D}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]\emergencystretch=1em
\title{\bfseries The span of singular matrices\\in real matrix spaces}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.25cm}
\thispagestyle{plain}
\begingroup
\renewcommand*\thefootnote{}
\endgroup
\begin{abstract}
Bourgain and Brezis \cite[Open Problem~4]{BB} asked when a real matrix space is
spanned by its singular elements. We prove that if the space takes each nonzero
vector onto the whole target and contains a nonzero singular matrix, then this
span has codimension at most three. At each positive codimension we determine
its largest dimension and classify the extremal spans. In codimension three
they are the quaternionic Hermitian matrices up to real changes of coordinates.
For arbitrary spaces of order $n$ we recover the span using at most $n$
univariate real root computations of degree at most $3^{2n}$. We also give a
dimension bound in terms of the codimension, sharp through codimension nine.
\end{abstract}
\begingroup\small
\linespread{0.95}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}

Let $X,Y$ be real vector spaces of the same dimension $n\ge1$. For a linear
subspace $\V\subseteq\Hom(X,Y)$ write
$$
 S(\V)=\spn_{\R}\{T\in\V:\rank T<n\},\quad
 \delta(\V)=\dim\V-\dim S(\V).
$$
When does $\delta(\V)$ vanish? Bourgain and Brezis asked this for arbitrary
real square matrices in \cite[Open Problem~4, p.~308]{BB}. The application
which led them to the question singles out the \emph{transitive} spaces,
those for which $\V x=Y$ for every $x\ne0$. We use the terminology of
Davidson, Marcoux and Radjavi \cite{DMR}.

In coordinates choose a basis $T_1,\ldots,T_b$ of $\V$ and consider
$$
 B(\xi)=[T_1\xi,\ldots,T_b\xi],\quad
 \mathbb A(\xi)y=B(\xi)^\tr y=(y(T_i\xi))_{i=1}^b,\quad y\in Y^* .
$$
Transitivity is precisely ellipticity of this first-order symbol. Identifying
$\V$ with $\R^b$ by the basis, we have
\begin{equation}\label{eq:common}
 S(\V)=\sum_{\xi\ne0}\ker B(\xi),\quad
 S(\V)^\perp=\bigcap_{\xi\ne0}\im\mathbb A(\xi).
\end{equation}
Indeed every singular matrix kills a nonzero vector, and orthogonal
complements take sums to intersections. This is the duality in
Van Schaftingen \cite[Proposition~6.2]{VS}. For $n\ge2$,
\cite[Theorem~1.3]{VS} characterizes the estimate
$$
 \|u\|_{L^{n/(n-1)}(\R^n)}\le K\|\mathbb A(D)u\|_{L^1(\R^n)}
 \quad (u\in C_c^\infty(\R^n,Y^*))
$$
by ellipticity and cancellation, the latter meaning that the intersection
in \eqref{eq:common} is zero. Here $D$ denotes differentiation in the real
coordinates of $X$ and $K$ may depend on the system. Bourgain and Brezis
\cite[Theorem~25 and Remark~15]{BB} proved the estimate under ellipticity
for a family of singular generators.

A positive value of $\delta(\V)$ gives an affine space of invertible matrices.
Indeed, if a hyperplane $H$ of $\V$ contains $S(\V)$ and $L\in\V\setminus H$,
then $L+H$ consists of invertible matrices. Equivalently, the only possible
real eigenvalue of a member of $L^{-1}H$ is zero. The dimension bound for
such spaces is $n(n-1)/2$ \cite{Qu,DSP}. De Seguins Pazzis \cite{DSP}
classified the spaces attaining this bound. His results on generation by
matrices of prescribed rank \cite{Rank} impose a bound on the codimension
in the ambient matrix space. A different generalization of the one-direction
bound concerns affine spaces of units in simple algebras and deeply
intransitive operator spaces \cite{Units}. In the division algebra
setting of \cite[Theorems~1.8 and~1.19]{Units} the module structure
is given at the outset. Here even the complex and quaternionic structures
in the equality cases must be recovered from real-linear maps.

The problem sheet \cite{PI} records the hyperplane criterion, the resulting
dimension threshold and several sufficient conditions for generation.
For instance, in even order a singular matrix of odd corank suffices under
transitivity. We ask how large the entire intersection in \eqref{eq:common}
can be if it is nonzero. For arbitrary $\V$ this amounts to controlling
$L+H$ for several independent parameters and all their nonzero linear
combinations. Under transitivity we can also pass to a smaller space of
maps from the kernel of a singular matrix to its cokernel.

\subsection{Main results}

We first describe the restriction imposed by transitivity.
Throughout, equivalence allows independent real changes of input and output
coordinates. We regard complex and quaternionic matrix spaces as real spaces
of maps on column vectors. The quaternionic columns form a right module.

\begin{theorem}\label{th:three}
Let $\V$ be transitive. If $\V$ contains a nonzero singular matrix, then
\begin{equation}\label{eq:three}
                         \delta(\V)\le3 .
\end{equation}
The positive values occur exactly in the indicated orders. The last column
is the maximum dimension of the singular span.
$$
\begin{array}{c|c|c}
 \delta(\V)&\text{orders}&\max\dim S(\V)\\ \hline
 1 & n\ge3 & n(n-1)/2\\
 2 & 2\mid n,\ n\ge6 & n(n-2)/4\\
 3 & 4\mid n,\ n\ge8 & n(n-2)/8
\end{array}
$$
If $\V$ has no nonzero singular matrix, then
$\delta(\V)=\dim\V=n\in\{1,2,4,8\}$, and all four orders occur.
\end{theorem}

For example, in order twelve the three positive codimensions allow
$\dim\V$ at most $67,32,18$, respectively. In order eight, left
multiplication on the octonions shows why the hypothesis on singular
matrices is needed.

To treat several directions at once, fix $1\le d\le\delta(\V)$, take any
subspace $H$ of codimension $d$ in $\V$ containing $S(\V)$ and choose a
complement $C$. Equivalently,
\begin{equation}\label{eq:pencil}
 \V=H\oplus C,\quad \dim C=d,\quad L+T\text{ is invertible for all }
                  0\ne L\in C,\ T\in H .
\end{equation}
In particular $H=S(\V)$ when $d=\delta(\V)$. A space is called nonsingular
if all its nonzero elements are invertible.

For an odd integer $k\ge1$ and $c\ge0$, $0\le e\le3$, define
$$
 \rho(2^{4c+e}k)=8c+2^e,\quad a(d)=\min\{N\ge1:\rho(N)\ge d\}.
$$
The matrix theorem of Adams, Lax and Phillips \cite{ALP} gives $d\le\rho(n)$
for any nonsingular $C$ of dimension $d$. We use only the necessity, which
follows directly from Adams \cite[Theorem~1.1]{Adams}. Normalize $C$ by
left multiplication to contain $I$. At each unit vector $x$ project the
remaining basis maps applied to $x$ orthogonally onto $x^\perp$. A dependence
would give a nonzero member of $C$ killing $x$, so these are $d-1$
independent tangent fields. In particular $a(d)\mid n$, since $\rho$
increases strictly with the exponent of two. This also applies to every
nonzero invariant subspace and invariant quotient of a normalized $C$.

\begin{theorem}\label{th:ell}
Assume \eqref{eq:pencil} and transitivity. With $a=a(d)$ we have
\begin{equation}\label{eq:ell}
 \dim H\le \sum_{j=1}^{n/a}(ja-d)=\frac{n(n+a-2d)}{2a}.
\end{equation}
Every singular $T\in\V$ satisfies
$$
 a(d)\mid\corank T,\quad a(d+1)\mid\rank T .
$$
For each $(d,n)$ in the table of Theorem~\ref{th:three}, equality in
\eqref{eq:ell} holds precisely when $H$ is equivalent to the corresponding
space below, with $m=n/a$.
\begin{equation}\label{eq:herm}
\begin{array}{c|c}
 d&H\\ \hline
 1&\{A\in M_m(\R):A^\tr=-A\}\\
 2&\{A\in M_m(\C):A^\tr=-A\}\\
 3&\{A\in M_m(\HH):A^*=A\}
\end{array}
\end{equation}
In each of these cases $H=S(\V)$.
\end{theorem}

For the first two models a real $d$-plane $C$ of real-linear maps gives a
transitive direct sum satisfying \eqref{eq:pencil} precisely when
$L\mapsto x^\tr(Lx)$ is an isomorphism from $C$ onto $\R$ or $\C$,
respectively, for every $x\ne0$. For the third model the corresponding
condition is that
\begin{equation}\label{eq:imag}
 C\longrightarrow\operatorname{Im}\HH,\quad L\longmapsto
                         \operatorname{Im}(x^*(Lx))
\end{equation}
be an isomorphism for every $x\ne0$. Thus the classification concerns
the spans and allows different complements. The real skew-symmetric case
also follows from \cite{DSP}. In its block upper triangular description
of a maximal space with trivial spectrum, a vector in the first block
has value space of dimension at most the size of that block minus one.
Transitivity of the extension by one direction forces a single block.

For general matrix spaces define the Hopf--Stiefel number $t_h(d)$ as the
least $s$ for which $(u+v)^s=0$ in $\mathbb F_2[u,v]/(u^d,v^h)$. Writing
$t_h=t_h(d)$ we have
\begin{equation}\label{eq:hopf}
 t_h=1+\max\{i+j:0\le i<h,\ 0\le j<d,\ 
          i\text{ and }j\text{ have disjoint binary supports}\}.
\end{equation}
Indeed $(u+v)^{2^l}=u^{2^l}+v^{2^l}$, so a nonzero term chooses one
variable for each binary digit. Thus $t_h$ is nondecreasing in $h$ and
$\max(h,d)\le t_h\le h+d-1$.

\begin{theorem}\label{th:bound}
Under \eqref{eq:pencil},
\begin{equation}\label{eq:main}
                \dim\V\le d+n^2-\sum_{h=1}^n t_h(d).
\end{equation}
For $1\le d\le9$ equality occurs with $H=S(\V)$ for every multiple $n$
of $a(d)$. For $d\ge10$ the inequality is strict. In all cases
\begin{equation}\label{eq:weak}
                     \dim\V\le d+\frac{n(n-d)}2 .
\end{equation}
If $d>1$, equality in \eqref{eq:weak} is possible only for $d=2,4,8$.
It holds precisely when, after normalizing $C$ to contain $I$, there
is a $C$-invariant flag from $0$ to $X$ with successive quotients of
dimension $d$, and $H$ consists of all maps taking each member of the
flag into its predecessor.
\end{theorem}

For instance, in even order $\dim\V>2+n(n-2)/2$ implies
$\delta(\V)\le1$, with a sharp threshold. We give a flag description
of equality in \eqref{eq:main} for even $d$, and quantitative
improvements for $d\ge10$ in \eqref{eq:strict} and \eqref{eq:strong}.

Finally, real quantifier elimination already decides generation
\cite{BPR}. One can ask whether there exist $b$ linearly independent
singular matrices in the space. The following procedure recovers the
span itself by solving for directions in \eqref{eq:common}.

\begin{theorem}\label{th:test}
Given a basis of $\V$, one can construct nonzero vectors $x_1,\ldots,x_l$,
$l\le n+1$, such that $S(\V)=\sum_{i=1}^l\ker B(x_i)$ in coefficient
coordinates. Besides exact real arithmetic, comparisons and polynomial
operations, the procedure uses at most $n$ calls, each returning all real
roots of one univariate polynomial of degree at most $3^{2n}$. Thus
generation holds if and only if the concatenated kernel bases have rank $b$.
\end{theorem}

The degree bound concerns root extraction. It gives no bound on total bit
complexity. The critical point equations are cubic in $2n$ variables
independently of $b$. Only the first $n$ coordinates need stay bounded
during the deformation.

\subsection{Organization}

Section~\ref{sec:test} proves the finite test. Sections~\ref{sec:general}
and~\ref{sec:extreme} prove the bounds for general spaces and give the sharp
constructions. In Section~\ref{sec:local} compression and alternating forms
give the divisibility and dimension estimates under transitivity.
Sections~\ref{sec:four} and~\ref{sec:eight} rule out the two possible
coranks in a minimal counterexample to \eqref{eq:three}.
Section~\ref{sec:herm} determines the extremal spans.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item Dimensions and spans are real unless a field is specified. We identify
$x\otimes\phi$ with the functional $T\mapsto\phi(Tx)$ on $\Hom(X,Y)$.
We write $\Ann U$ for an annihilator in the relevant dual space.
\item $T^*$ denotes the dual map, except that on quaternionic matrices
it denotes the conjugate transpose. A transpose $T^\tr$ over $\C$ does
not involve conjugation.
\item $\PP(U)$ and $\Sph(U)$ denote the real projective space and the
unit sphere of a Euclidean space $U$. For a nonzero $L_0\in C$, replacing
$\V$ by $L_0^{-1}\V$ preserves the hypotheses and gives $X=Y$, $I\in C$.
\end{itemize}

\section{A finite test for generation}\label{sec:test}

For constant-rank symbols, exact polynomial potentials are available
by Rai\c{t}\u{a} \cite[Theorem~1]{Raita} and Arroyo-Rabasa and Simental
\cite[Theorem~2]{AS}. If the columns of a polynomial matrix span
$\ker B(x)$ for $x\ne0$, their coefficients together span $S(\V)$.
We recall a direct formula in the transitive case.

Write $S=\sum_{x\ne0}\ker B(x)$ in $\R^b$. If $\V$ is transitive, set
$G(x)=B(x)B(x)^\tr$. Then
$$
           \det G(x) I_b-B(x)^\tr\operatorname{adj}(G(x))B(x)
$$
is $\det G(x)$ times the projection onto $\ker B(x)$ for $x\ne0$.
Consequently $S$ is the column span of all coefficient matrices of
this polynomial. Indeed, a row annihilates the coefficients if and only
if it annihilates the values. This proof by
coefficients would miss exceptional kernels if one used a potential valid
only at points of generic rank. For diagonal matrices $B(x)$ is generically
invertible, whereas singular coordinate projections span the space for $n\ge2$.

Another way to recover $S$ would be to use the exact greedy procedure of
Nakatsukasa, Soma and Uschmajew \cite{NSU}. If a matrix of least rank outside
the current span is found at each step, the elements of rank below
$n$ in the resulting basis span $S$. The rank minimizations are themselves
nontrivial. Henrion, Naldi and Safey El Din \cite{HNS} give algorithms
for sampling real low-rank loci under genericity hypotheses. A sample from
each connected component alone need not span a cone, which is connected
through the origin. We use a direction depending on the subspace already
found, without a genericity hypothesis on $\V$.

\subsection{A critical point detecting a missing direction}

We use critical points, multiplication matrices and univariate
representations, as in real algebraic geometry~\cite{BPR,Rou}.
The choice of the polynomial below allows a loss of rank in the limit.
Fix $0\ne\lambda\in\R^b$. For $t>0$ and $x,y\in\R^n$ define
\begin{equation}\label{eq:probe}
\begin{aligned}
 P_t(x,y)={}&|\lambda-B(x)^\tr y|^2
          +t\left(|y|^2+\sum_{i=1}^n y_i^4\right)\\
       &-2|\lambda|^2(|x|^2-1)^2-t\sum_{i=1}^n x_i^4 .
\end{aligned}
\end{equation}

\begin{lemma}\label{le:critical}
If $\lambda\notin S^\perp$, there are $t_j\downarrow0$ and real critical
points $(x_j,y_j)$ of $P_{t_j}$ such that $x_j\to x_*\ne0$ and
$\lambda\notin(\ker B(x_*))^\perp$.
\end{lemma}

\begin{proof}
For fixed $x$ the function of $y$ is coercive with Hessian at least
$2tI$. Its unique minimizer depends smoothly on $x$ by the implicit
function theorem. The minimum $m_t(x)$ satisfies
$$
           m_t(x)\le P_t(x,0)\le|\lambda|^2(1-2(|x|^2-1)^2).
$$
Thus it attains a maximum at some $x_t$. Taking $y_t$ to minimize
at $x_t$ gives a critical point of $P_t$ by the chain rule.

Choose a unit vector $x$ for which the projection of $\lambda$ onto
$\ker B(x)$ has length $c>0$. Then $m_t(x_t)\ge c^2-t$, since
$\sum_i x_i^4\le1$. For all sufficiently small $t$, the upper bound above
keeps $x_t$ in a compact annulus. Along a subsequence let $x_t\to x_*$.
For every fixed $y$ we have
$$
 c^2\le\limsup m_t(x_t)\le
         |\lambda-B(x_*)^\tr y|^2-2|\lambda|^2(|x_*|^2-1)^2 .
$$
Taking the infimum over $y$ gives the desired conclusion. There is no
boundedness requirement on $y_t$ and no passage to the limit in the
orthogonal projections.
\end{proof}

\subsection{Elimination using only the bounded coordinates}

Let $N=2n$, $D=3^N$, $z=(x,y)$. We describe a computation over
$\R(t)$ involving the list $\mathcal B$ of the $D$ monomials in $z$
with each exponent at most two. For every $i\le n$ we construct a
$D$ by $D$ matrix $M_i(t)$ with the following property. At each real
critical point and for every sufficiently small $t>0$, the column
$v(z)$ of values of $\mathcal B$ satisfies
\begin{equation}\label{eq:mon}
                         M_i(t)v(z)=x_i v(z).
\end{equation}

After division by $4$ or $-4$, the gradient equations have the form
$$
          t z_j^3+Q_j(z)+R_j(z,t)=0,\quad 1\le j\le N ,
$$
where $Q_j$ is homogeneous cubic and independent of $t$, and
$\deg_z R_j\le2$. In increasing total degree $h$ from $3$ through
$2N+1$, consider each monomial $z^\alpha$ of degree $h$ outside
$\mathcal B$. Choose one index $j$ with $\alpha_j\ge3$ and multiply
its equation by $z^{\alpha-3e_j}$. On the degree $h$ monomials outside
$\mathcal B$ the resulting square system has coefficient matrix
$tI+C_h$ with $C_h$ constant. Its determinant is monic in $t$.
Solve for these monomials, retaining those in $\mathcal B$ and using
the preceding degrees to reduce all terms of lower degree.
This gives the rows of $M_i(t)$ by reducing each product of $x_i$
with a monomial in $\mathcal B$. The degree limit suffices since
$\max_{\mathcal B}\deg=2N$. Only finitely many values of $t$ are
excluded. The construction proves \eqref{eq:mon} by evaluation,
without any assumption that the critical points are simple.

Form the polynomial in $s$ and $u=(u_1,\ldots,u_n)$
$$
                 R(t,s,u)=\det\left(sI_D-\sum_i u_i M_i(t)\right).
$$
Clear the denominators in $t$ and take the lowest nonzero coefficient
in $t$, denoting it by $p(s,u)$. Such a coefficient exists since $R$
is monic in $s$. For all sufficiently small $t>0$ the matrices are defined. At a
critical point $v(z)\ne0$, as the list includes
the constant. By \eqref{eq:mon} we have $R(t,u\cdot x,u)=0$ for every $u$.
Divide the cleared polynomial by the lowest power of $t$ and pass to
any finite limit $x_j\to x_*$ along critical points as $t_j\to0$.
We obtain the polynomial identity
\begin{equation}\label{eq:limit}
                            p(u\cdot x_*,u)=0 .
\end{equation}
In particular, if $p$ has degree zero in $s$, there is no such finite limit.

Otherwise compute the monic square-free part $q$ of $p$ in $\R(u)[s]$
by a gcd with $\partial_s p$ and normalization. Choose an integer
vector $u_0$ at which the coefficient denominators and the discriminant
of $q$ are nonzero. Such a choice takes finitely many evaluations,
since a nonzero polynomial cannot vanish on a product of grids with
more points in each coordinate than its degree.
For every real root $\alpha$ of $q(s,u_0)$ take the vector
\begin{equation}\label{eq:vector}
              x_\alpha=-\frac{\nabla_u q(\alpha,u_0)}
                                  {\partial_s q(\alpha,u_0)}
\end{equation}
and discard the zero vector. The monic linear factor $s-u\cdot x_*$ in
\eqref{eq:limit} survives in $q$. Differentiating
$q(u\cdot x_*,u)=0$ proves that $x_*$ is returned at
$\alpha=u_0\cdot x_*$. The list may contain other vectors.
Every nonzero vector on it gives a subspace of $S$ by taking its kernel,
which is all we need for the test.

\subsection{Recovery of the whole span}

\begin{proof}[Proof of Theorem~\ref{th:test}]
If $\V=0$ there is nothing to compute. Start with the two orthogonal
spaces $U=\ker B(e_1)$ and $W=0$ in $\R^b$. Maintain $U\subseteq S$
and $W\subseteq S^\perp$. If $U\oplus W\ne\R^b$, choose any nonzero
$\lambda\perp U\oplus W$ and perform the computation above.
If a direction on the list gives a kernel increasing $U$, add that
kernel to $U$ and retain the direction. Otherwise Lemma~\ref{le:critical}
and \eqref{eq:vector} imply $\lambda\in S^\perp$, so add $\lambda$ to $W$.
In either case the sum of the dimensions increases. Indeed if $\lambda\notin S^\perp$, the detected
kernel contains a vector pairing nontrivially with $\lambda$ and so cannot
be contained in $U$. The initial deficit is $\rank B(e_1)\le n$. At termination $U=S$ and $W=S^\perp$.
Each step uses at most one real univariate root computation of degree
at most $D$. The retained directions, counting the initial $e_1$, have
the asserted property.
\end{proof}

For $\V$ the real symmetric two by two matrices, $B(x)$ has rank two
for every nonzero $x$. Its kernels are lines, and at $e_1,e_2,e_1+e_2$
the coefficient triples in the order $(a_{11},a_{12},a_{22})$ can be
taken as $(0,0,1),(1,0,0),(1,-1,1)$. Thus three directions are needed
in this case.

\section{Dimension bounds from inverse images}\label{sec:general}
\subsection{A tensor estimate}

Take $C,H$ as in \eqref{eq:pencil} and normalize so that $I\in C$.
For every $x\ne0$ we have
\begin{equation}\label{eq:disjoint}
                 \dim Cx=d,\quad Hx\cap Cx=0 .
\end{equation}
Indeed a nonzero parameter $L$ with $Lx=Tx$ for some $T\in H$ would
make $L-T$ singular. These pointwise conditions also imply \eqref{eq:pencil}.

We first estimate a space of rank-one functionals. A local cone below
is a real analytic submanifold of $X\setminus\{0\}$ closed locally
under radial multiplication by scalars near one. We can always shrink
the neighborhood under consideration.

\begin{lemma}\label{le:tensor}
Let $E_x\subset F^*$ vary analytically on a local cone of dimension $m$.
Assume that $\dim E_x=\ell\ge1$ and $E_x$ is locally constant along rays. Suppose on every smaller open patch the vectors $x$
span a space of dimension $s$ and the subspaces $E_x$ together span
a space of dimension $k$. Then
\begin{equation}\label{eq:tensor}
 \dim\spn\{x\otimes E_x\}\ge
            mk-\binom{k-\ell+1}{2}+\ell(s-m).
\end{equation}
\end{lemma}

\begin{proof}
Choose $m$ linear forms independent on the tangent space at a point
$x_0$ and with values $1,0,\ldots,0$ there. This is possible since
$x_0$ belongs to the tangent space. Slice the cone at level one of the
first form and use the others as coordinates $u_1,\ldots,u_{m-1}$.
The slice retains both spanning dimensions by radial invariance.
Write $x=x(u)$ and choose an analytic frame $\phi_1(u),\ldots,\phi_\ell(u)$
for $E_x$. The space on the left of \eqref{eq:tensor} has dimension
at least the rank of the map
$$
 \Hom(X,F)\longrightarrow\{\text{analytic germs with values in }\R^\ell\},
 \quad T\longmapsto(\phi_i(u)(Tx(u)))_{i=1}^\ell .
$$
In fact the annihilator of the rank-one functionals lies in its kernel.

The image contains all products of a restricted linear form on $X$
with $f_y(u)=(\phi_i(u)(y))_{i=1}^\ell$, $y\in F$.
These two factor spaces have dimensions $s$ and $k$. Order Taylor
monomials first by degree, then lexicographically, then by component,
and use the first nonzero term. Multiplication by a scalar germ shifts
the leading monomial by its leading exponent. Choose a basis of the
second space with distinct leading terms. This is finite-dimensional
elimination, since some finite Taylor truncation is injective by
analyticity. Exactly $\ell$ leading terms are constant, one in each
component, by independence of the frame at zero.

First multiply by $1,u_1,\ldots,u_{m-1}$. In one component, two
distinct leading monomials produce at most one coincidence among
their two lists of products. Indeed each nonzero ordered difference
of vectors in $\{0,e_1,\ldots,e_{m-1}\}$ occurs once. If $k_i$ leading
terms are in component $i$, we thus have at least
$$
             mk-\sum_i\binom{k_i}{2}\ge mk-\binom{k-\ell+1}{2}
$$
distinct leading terms since every $k_i\ge1$. Extend the first factor
basis by $s-m$ germs with distinct leading monomials of degree at least
two, subtracting the constant and linear parts before elimination.
For each component multiply these extra germs by one second factor
basis vector of highest leading degree in that component. Their leading
terms are distinct and have higher degree than any term previously
counted in that component. This adds $\ell(s-m)$ independent products.
\end{proof}

\subsection{An analytic family of directions}

Let $\A=H^\perp\subset X\otimes X^*$ under the pairing in the introduction.
For an output subspace $F\subset X$ write
$$
 \A_F=(I\otimes\operatorname{res}_F)\A,\quad
 U_F=\spn\{L^{-1}F:0\ne L\in C\},\quad s_F=\dim U_F .
$$
For $h=\dim F>0$ consider the rational map
\begin{equation}\label{eq:inverse}
          (L,z)\longmapsto x=L^{-1}z,\quad
               0\ne L\in C,\quad 0\ne z\in F.
\end{equation}
Its derivative has image $L^{-1}(F+Cx)$ by differentiation of $Lx=z$.
Choose a point of maximum rank and a small neighborhood of constant
rank. By the analytic constant rank theorem its local image is a cone
of dimension
$$
                 m=h+d-r,\quad r=\dim(F\cap Cx)\ge1 .
$$
In particular $r\le d$. The cone spans $U_F$ even on a smaller patch.
Indeed a linear equation vanishing there gives a rational identity on
an open set of parameters in \eqref{eq:inverse}. Clearing the
determinant gives a polynomial identity on the entire parameter space.

We can therefore work on any smaller relatively open patch which
is a local cone, as scalar multiplication is realized by varying $z$.
On this cone let $E_x$ be the image of $\Ann(Hx)$ under restriction to
$F$. It is the annihilator in $F^*$ of $Hx\cap F$, and
$x\otimes E_x\subset\A_F$. The restriction of $E_x$ to $F\cap Cx$
is surjective onto its dual by \eqref{eq:disjoint}.
Shrink the cone successively to where the ranks of $Hx$ and $Hx+F$
are constant, taking the maximum on the current patch in each case.
Then $E_x$ is analytic by elimination using nonzero minors and has
dimension $\ell\ge r$. The span of the $E_x$ has constant dimension
$k$ on all smaller patches by analytic continuation of a local frame
on a connected patch.

\subsection{A contribution from each output dimension}

Let $F'$ be the common kernel in $F$ of the preceding $E_x$, so that
$\dim F'=h-k$. The map $\A_F\to\A_{F'}$ is onto and its kernel contains
the span in Lemma~\ref{le:tensor}. Thus, with $s=s_F$,
\begin{align}
 \dim\A_F-\dim\A_{F'}
 &\ge mk-\binom{k-r+1}{2}+r(s-m)\label{eq:step}\\
 &\ge (s-m)+\sum_{j=1}^k\min(s,h+d-j).\label{eq:gain}
\end{align}
For the first line we used $\ell\ge r$. For the second, the terms before
$r(s-m)$ sum to $\sum_{j=1}^k\min(m,h+d-j)$. Replacing $m$ by $s$
can increase only the terms with $j<r$, by at most $s-m$ each.

For each $h$ set $\tau_h=\min_{\dim F=h}s_F$. This sequence is
nondecreasing by inclusion. Starting at $F=X$ iterate the restriction
until the zero subspace is reached. Each index $l=h-j+1$ between one
and $n$ occurs exactly once. Since $\A_X=\A$ and $\A_0=0$, this proves
\begin{equation}\label{eq:tau}
        n^2-\dim H\ge \sum_{l=1}^n\min(\tau_l,l+d-1).
\end{equation}

There is a map of real projective spaces
$$
         \PP(C)\times\PP(F)\longrightarrow\PP(U_F),\quad
                       ([L],[z])\longmapsto [L^{-1}z].
$$
Its pullback of the tautological line is isomorphic to the tensor
product of the two tautological lines. On unit representatives the
formula mapping $L\otimes z$ to $L^{-1}z$ is compatible with both
sign changes. This gives a fiberwise linear isomorphism on the lines.
Taking first Stiefel--Whitney classes gives $u+v$ for the pulled back
class, where $u,v$ are the two generators. The mod two cohomology
ring of the product is $\mathbb F_2[u,v]/(u^d,v^h)$, with a generator
zero for a factor of dimension zero. Thus $(u+v)^{s_F}=0$ and
$s_F\ge t_h$. This is the Hopf--Stiefel obstruction, here applied to
inverse images. See~\cite{MS} for the line bundle and cohomology formulas.
Using $t_h\le h+d-1$ in \eqref{eq:tau} proves \eqref{eq:main}.

We also have a simpler bound and a useful equality condition.
Omitting $r(s-m)$ in \eqref{eq:step}, write the rest as
\begin{equation}\label{eq:gap}
 \frac{h(h+d)-(h-k)(h-k+d)}2+
              \frac{(d-r)k+(r-1)(k-r)}2 .
\end{equation}
Summing gives \eqref{eq:weak}. For $d>1$ equality requires
$r=k=d$ at each step. Then $Cx\subset F$ on the patch, so $x\in F$
since $I\in C$. As $m=h$, the patch contains a relatively open set
in $F$ and every $L\in C$ preserves $F$. Also $E_x$ is constant
there since $\ell=k$, hence $Hx\cap F=F'$. At the first step
$Hx\subset F$ automatically, giving $HF\subset F'$ by linearity.
At every later step this inclusion into the current space follows
from the preceding step, so $H$ lowers the entire flag. The space
of all maps lowering it has dimension $n(n-d)/2$, hence is $H$.

Conversely, each nonzero $L$ induces an isomorphism on every successive
quotient and adding a flag-lowering operator preserves these maps.
This proves the converse and gives a $d$-dimensional nonsingular
space on each quotient of dimension $d$. The inequality $d\le\rho(d)$
forces $d=2,4,8$ for $d>1$.

\section{Sharpness and invariant flags}\label{sec:extreme}
\subsection{The role of a full flag}

Given a nonsingular $d$-dimensional space $C$ of operators from $X$ to
$Y$, fix a basis $e_1,\ldots,e_n$ of $Y$ and let
$F_h=\spn(e_1,\ldots,e_h)$. Use the notation $U_{F_h}$ of
Section~\ref{sec:general}, which makes sense without normalization.
Take
\begin{equation}\label{eq:rows}
 H=\left\{x\longmapsto\sum_{h=1}^n \phi_h(x)e_h:
                        \phi_h\in\Ann U_{F_h}\right\}.
\end{equation}
For $T\in H$ and $0\ne L\in C$ the map $TL^{-1}$ takes $F_h$ into
$F_{h-1}$, with $F_0=0$. It is nilpotent, so $T$ is singular and
$L+T$ is invertible. Thus $H=S(H\oplus C)$ and
$\dim H=n^2-\sum_h s_{F_h}$. Equality in \eqref{eq:main} follows
whenever $s_{F_h}=t_h$ for every $h$.

For even $d$ this construction describes all equality cases in
\eqref{eq:main}. Namely, there is a full flag with $s_{F_h}=t_h$
for every $h$ and $H$ is given by \eqref{eq:rows}. Indeed, at every step of the proof of \eqref{eq:gain}
equality forces $s=m$, since replacing $m$ by $s$ in the sum increases
only the terms with $j<r$. We must have
$$
           t_{h-j+1}=\min(m,h+d-j),\quad 1\le j\le k.
$$
If $k>r$, the two indices $j=r,r+1$ give $t_l=l+d-1$ at consecutive
values of $l$. By \eqref{eq:hopf} this requires $l-1$ and $d-1$ to
have disjoint binary supports at both values. This is impossible as
$d-1$ is odd. Thus $k=\ell=r$, $E_x$ is constant on the patch and
$Hx\cap F=F'$ there. At the initial step $H U_F\subseteq F$.
Whenever this holds, the patch spans $U_F$, so $H U_F\subseteq F'$.
Hence $H U_{F'}\subseteq F'$ for the next step. Fill in a full flag
between consecutive subspaces. For $h-k<l\le h$ we have
$$
            m=t_l\le s_{F_l}\le s_F=m,\quad H U_{F_l}\subseteq F_{l-1}.
$$
These inclusions place $H$ inside \eqref{eq:rows}, and equality of
dimensions proves the assertion.

\subsection{Constructions through nine parameters}

Let $b_0$ be the least power of two at least $d$. The lower bits in
\eqref{eq:hopf} give
\begin{equation}\label{eq:period}
        t_{h+b_0}=b_0+t_h,\quad t_{b_0}=b_0 .
\end{equation}
In fact the bits of $j$ are confined to the first block of $b_0$
integers. In computing $t_{h+b_0}$ with $i\ge b_0$, subtracting $b_0$
from $i$ preserves disjointness. The terms with $i<b_0$ are smaller.
For $d\le9$ we have $a(d)=b_0$. The following table is obtained
directly from \eqref{eq:hopf}. The last column gives the maximum of
$\dim H$ at order $b_0$.
$$
\begin{array}{c|c|l|r}
 d& b_0 &(t_1,\ldots,t_{b_0}) & \dim H\\ \hline
 1&1&1&0\\
 2&2&2,2&0\\
 3&4&3,4,4,4&1\\
 4&4&4,4,4,4&0\\
 5&8&5,6,7,8,8,8,8,8&6\\
 6&8&6,6,8,8,8,8,8,8&4\\
 7&8&7,8,8,8,8,8,8,8&1\\
 8&8&8\text{ throughout}&0\\
 9&16&9,10,\ldots,16\text{ followed by eight copies of }16&28
\end{array}
$$
It suffices to realize a flag with $s_{F_h}=t_h$ in each basic order.
On a multiple of that order repeat the same $L$ in all diagonal blocks
and append the flags in order. Each completed block contributes $b_0$
to the dimension of the inverse-image span, as required by
\eqref{eq:period}.

For $d=1,2,4,8$ take all left multiplications in the real normed
division algebra of dimension $d$. For fixed $z\ne0$ the inverse images
$|u|^{-2}\bar u z$ span the algebra as $u$ varies, by invertibility
of right multiplication by $z$. We use the elementary identities
$\bar u(ux)=|u|^2x$ and $\langle u v,w\rangle=\langle u,w\bar v\rangle$
in these algebras, including the octonions~\cite{Baez}. In particular
the following argument does not reassociate three arbitrary factors.

For $d=3,5,9$ take $\mathbb D=\C,\HH,\OO$, respectively, and
$c=\dim_{\R}\mathbb D=d-1$. On $\mathbb D\oplus\mathbb D$ use
$$
              L_{s,u}(x,y)=(s x-\bar u y,u x+s y),
                    \quad s\in\R,\ u\in\mathbb D.
$$
For nonzero parameters the inverse is $L_{s,-u}/(s^2+|u|^2)$.
Take $F_c=\mathbb D\oplus0$. For $1\le h\le c$ the inverse images
of $F_h$ span $F_h+(0\oplus\mathbb D)$. Take $u=0$ for the first summand. For the second, take $s=0$ and
use that $u x$ fills $\mathbb D$ for any fixed $x\ne0$. This gives
$s_{F_h}=h+c$ up to $c$, and full dimension thereafter.

For $d=7$ use left multiplications on $\OO$ by a real hyperplane of
parameters and start with $F_1=\R 1$. Its inverse images span the
conjugate hyperplane. For $d=6$ take a complex subalgebra $P$ of
$\OO$, $F_1=\R 1$, $F_2=P$ and all left multiplications by $u\in P^\perp$.
For $v,w\in P$ we have
$\langle\bar u v,w\rangle=\langle\bar u,w\bar v\rangle=0$.
Thus $L_u^{-1}P\subset P^\perp$ when $u\ne0$, while the inverse images
of $F_1$ already span $P^\perp$. In both cases the remaining entries
of the table are forced by $s_{F_h}\ge t_h$. This proves sharpness. 

The hypothesis of deep
intransitivity in \cite[Theorem~1.21]{Units} need not hold here. For $d=2$
and $n=4$ the full space of maps from the second block into the first,
zero on the first block, takes a nonzero vector of the second block onto
the first. Restricting the target to the first block therefore violates
the required intransitivity.

\subsection{A strict improvement in higher codimension}

We give a quantitative form of the strict inequality in
Theorem~\ref{th:bound}. The following low-rank argument will force
some of the dimensions $s_F$ to be larger than $t_h$.

\begin{lemma}\label{le:small}
Suppose $I\in C$, $d\ge5$ and $s_F-\dim F\le2$. Then $U_F$ is
invariant under $C$.
\end{lemma}

\begin{proof}
Write $G=U_F$ and $r=\dim G-\dim F$. The case $r=0$ follows from
$L^{-1}F=F$ for all nonzero $L\in C$. Otherwise let $\pi:X\to X/F$.
The space $\mathcal M=\{\pi L|_G:L\in C\}$ has dimension $d$, and
every nonzero member has rank $r$, since its kernel is $L^{-1}F$.
These kernels together span $G$. We show that all images lie in a
fixed $r$-plane, necessarily $G/F$ by taking $L=I$.

A linear space of matrices of rank at most one has either a common
image line or a common row factor. Indeed two simple tensors with
independent first and independent second factors have sum of rank two.
If a pair has independent first factors, comparison with both members
forces every second factor into their common line. This proves the
assertion for $r=1$, since a common row factor would fix the kernel.

For $r=2$ choose bases in which some $M_0$ has an identity block of
size two and all other entries zero. For
$M=\left(\begin{smallmatrix}A&B\\ C'&D\end{smallmatrix}\right)\in\mathcal M$
the Schur complement in $M_0+tM$ vanishes for small $t$. Its first
three coefficients give
$$
                         D=0,\quad C'B=0,\quad C'AB=0 .
$$
If all $C'$ vanish we are done. If all $B$ vanish the kernels are fixed,
a contradiction. Thus on a dense open set both $B,C'$ are nonzero
and have rank one. By continuity all $B$ have rank at most one.
If their images lie in a fixed line $\R v$, on this dense set
$\ker C'=\R v$ and $Av\in\R v$. These relations, with containment in
the kernel, extend linearly to every $M$. Then every $M$ takes the
hyperplane $\R v\oplus\ker M_0$ into a fixed line. Since every nonzero
$M$ has rank two, its kernel lies in that hyperplane, a contradiction.

In the remaining case the $B$ have a common row factor and their
images span the first two coordinates. Their space has dimension
at most two. If $B(M)=0$, polarization of $C'B=0$ shows that
$C'(M)$ kills all these images and is zero. Such $M$ are supported
on the two by two block $A$, which is invertible for $M\ne0$.
Evaluation at a fixed nonzero two-vector bounds this space by dimension
two. This would give $d\le4$, proving the lemma.
\end{proof}

Now let $d\ge10$. Write $a=a(d)$. We have $a>b_0$, since
$\rho(16)=9$ and $\rho(2^j)\le2^{j-1}$ for $j\ge5$. The latter holds
at $j=5$ and persists since each doubling increases $\rho$ by at most four.
Whenever $1\le j\le n$, $b_0\mid j$ and $a\nmid j$, one has
$t_j=t_{j-1}=t_{j-2}=j$ by \eqref{eq:period} and the carry-free
pairs $(j-2,1),(j-3,2)$. For $l=j,j-1,j-2$, none of $l,l+1,l+2$
is divisible by $a$. Any nonzero invariant subspace of $C$ has
dimension divisible by $a$, so Lemma~\ref{le:small} gives
$\tau_l\ge l+3$. In \eqref{eq:tau} the three contributions therefore
increase by at least $3,2,1$ over $t_l$. These triples are disjoint.
We have proved
\begin{equation}\label{eq:strict}
      \dim\V\le d+n^2-\sum_{h=1}^n t_h-6(n/b_0-n/a).
\end{equation}
This completes the proof of Theorem~\ref{th:bound}.
\subsection{A stronger bound from exterior powers}

The estimate in \eqref{eq:strict} uses only small ranks and the vector
field bound. We refine it using the stable class of the complementary
bundle. For $d\ge10$ set $A=\nu_2(a)$, where $\nu_2$ denotes the exponent
of two. For each $j$ with $b_0\mid j$ and $a\nmid j$ define
$$
 R_j=\max\left(\{4\}\cup
  \{1\le R\le d-1:R-1-\nu_2(R)<A-\nu_2(j)\}\right).
$$

\begin{proposition}\label{pr:window}
Under \eqref{eq:pencil} with $d\ge10$,
\begin{equation}\label{eq:strong}
 \dim\V\le d+n^2-\sum_{h=1}^n t_h(d)-
 \sum_{\substack{1\le j\le n\\ b_0\mid j,\ a\nmid j}}\binom{R_j+1}{2}.
\end{equation}
\end{proposition}

\begin{proof}
Let $Z=\PP(C)$ and let $\lambda$ be its tautological real line.
Write $\eta=[\lambda]-1$ in real $K$-theory and
$\xi=[\lambda_\C]-1$ in complex $K$-theory. The computations of Adams
\cite[Theorems~7.3 and~7.4]{Adams} give cyclic reduced groups generated
by $\xi$ and $\eta$, respectively. The order of $\eta$ is
$2^{\varphi(d-1)}=a$, where $\varphi(k)$ counts the integers in
$[1,k]$ congruent to $0,1,2,4$ modulo eight. The equality with $a$
follows from the definition of $\rho$ by counting each complete
block of eight and then the remaining residues. The two generators
satisfy $\eta^2=-2\eta$ and $\xi^2=-2\xi$, since the line squares
are trivial.

We need a restriction on an oriented real three-plane bundle $E'$ on $Z$.
It is the bundle of traceless skew-Hermitian endomorphisms of some
complex two-plane bundle $P$. Indeed conjugation identifies
$PU(2)$ with $SO(3)$ on this real three-space. The covering by unit quaternions gives surjectivity, and scalar
matrices are the kernel in $U(2)$. This central extension gives a lifting problem with fiber
$BU(1)=K(\mathbb Z,2)$ over $BSO(3)$. The base of this universal
fibration is simply connected, so the only possible obstruction lies in
$H^3(Z;\mathbb Z)=0$ by the cellular cohomology of real projective
space, since $d-1\ge9$. Equivalently one lifts over successive
skeleta, with obstruction groups $H^{q+1}(Z;\pi_q(BU(1)))$, as in the obstruction theory of
\cite[Section~4.3]{Hat}.

Write $[P]=2+u\xi$ and $[\det_\C P]=1+\theta\xi$ with $\theta=0$ or $1$.
In fact complex line bundles are classified by $H^2(Z;\mathbb Z)=\mathbb Z/2$,
and $\lambda_\C$ is nontrivial since its realification has nonzero
second Stiefel--Whitney class $w_1(\lambda)^2$.
For a class $r+v\eta$, the total exterior power is
$$
 (1+z)^r\left(1+\eta\,\frac{z}{1+z}\right)^v .
$$
This follows from multiplicativity on direct sums, extended to virtual
differences by division of power series. The same formula holds with
$\xi$ in complex $K$-theory. The quadratic coefficient is
$\binom r2+v(r-v)\eta$ or its complex counterpart. Thus
$\theta\xi=u(2-u)\xi$. Applying the additive realification map gives
$2\theta\eta=2u(2-u)\eta$ and $[P_\R]=4+2u\eta$.
A Hermitian metric gives
$$
 \Lambda^2_\R P_\R \simeq \mathbf1\oplus E'\oplus(\det_\C P)_\R .
$$
Indeed the real forms of type $(1,1)$ correspond to skew-Hermitian
endomorphisms, which split into the scalar and traceless parts.
The other real summand is the realification of the determinant dual,
isomorphic as a real bundle to the determinant. Comparing quadratic
coefficients now gives
$$
 [E']-3=(4u(2-u)-2\theta)\eta=2\theta\eta.
$$

Fix an index $j$ in the sum and write $R=R_j$, $h=j-i$ with $0\le i<R$.
We show $\tau_h\ge h+R$. Otherwise for some $h$-plane $F$ we would
have $\dim U_F\le h+R-1$. The inverse image map gives an injection of
$h\lambda$ into the trivial bundle with fiber $U_F$. For a unit
representative $L$ send $L\otimes y$ to $L^{-1}y$ for $y\in F$,
which is consistent under sign change. Enlarging the trivial bundle
if necessary and taking a complement gives a bundle $E$ with
$$
                E\oplus h\lambda\simeq(h+R-1)\mathbf1,\quad
                [E]=R-1+(i-j)\eta.
$$
When $R=4$, take $E'=E$ if $i$ is even and $E'=E\otimes\lambda$
otherwise. Its class is $3+c\eta$ with $c=-j,2+j,2-j,j$ for
$i=0,1,2,3$, respectively. In all cases $c$ is even, so $w_1(E')=0$.
Hence $c\equiv2\theta\bmod a$. Reducing first modulo $b_0\ge16$ forces
$\theta=0$ for $c=\pm j$ and $\theta=1$ for $c=2\pm j$.
Both possibilities give $a\mid j$, a contradiction.

For $R>4$ the coefficient of $z^R$ in the total exterior power of $E$
vanishes. In the expansion above each term indexed by $l<R$ contains
$z^l(1+z)^{R-1-l}$, of degree below $R$. Hence
$$
 0=\binom{i-j}{R}\eta^R,\quad
              a\mid 2^{R-1}\binom{i-j}{R}.
$$
In the numerator of the binomial coefficient one factor is $-j$,
and every other factor $-j+k$ has $\nu_2(-j+k)=\nu_2(k)$ since
$0<|k|<b_0$. Therefore
$$
 \nu_2\binom{i-j}{R}=\nu_2(j)-\nu_2(R)-\nu_2\binom{R-1}{i}.
$$
This contradicts the defining strict inequality for $R$.

Finally $t_{j-i}=j$ by monotonicity, \eqref{eq:period} and the
carry-free pair $(j-1-i,i)$. In \eqref{eq:tau} we gain at least
$R-i$ for this index since $R\le d-1$. The index intervals are disjoint
as $R_j<b_0$, proving \eqref{eq:strong}.
\end{proof}

For $d=10$ the improvement in \eqref{eq:strong} is
$10(n/16-n/32)$. The exact maximum for $d\ge10$ is not determined here.

\section{Compression and alternating forms}\label{sec:local}
\subsection{The largest singular rank}

Fix a transitive space $\V$ and a decomposition $\V=H\oplus C$
as in \eqref{eq:pencil}, allowing also $d=0$, $H=\V$, $C=0$ in
this subsection. For any $x\ne0$,
\begin{equation}\label{eq:eval}
             Y=Hx\oplus Cx,\quad \dim Hx=n-d,\quad\dim Cx=d .
\end{equation}
Indeed a dependence between the two spaces of values with nonzero
parameter in $C$ would contradict \eqref{eq:pencil}. Transitivity
is symmetric under duality, since it says that for every nonzero
$x\in X$ and $y\in Y^*$ some $T\in\V$ satisfies $y(Tx)\ne0$.
Thus $\dim H^*y=n-d$ for every $y\ne0$, where $H^*y=\{T^*y:T\in H\}$.

Let $T$ be singular, $F=\ker T$, $W=T(X)$, $q=\dim F$, and let
$\pi:Y\to Y/W$ be the quotient map. Define
$$
          \Phi:\V\to\Hom(F,Y/W),\quad \Phi(S)=\pi S|_F .
$$
For $0\ne x\in F$ and $u\in X$ we have $Tu=t^{-1}T(x+tu)\in H(x+tu)$
when $t\ne0$. The spaces of values on the right converge to $Hx$
by constant rank. Therefore
\begin{equation}\label{eq:image}
                    W\subseteq Hx\quad(0\ne x\in F).
\end{equation}
It follows from \eqref{eq:eval} that $\Phi(\V)$ is transitive and
$\Phi(\V)=\Phi(H)\oplus\Phi(C)$ has $\dim\Phi(C)=d$
and satisfies the invertibility condition in \eqref{eq:pencil}. In fact
if $(L+S)x\in W$ for $0\ne x\in F$, $L\in C$ and $S\in H$, then
$Lx\in Hx$ by \eqref{eq:image}, forcing $L=0$. Thus the compressed
sums with $L\ne0$ are injective between spaces of the same dimension.
In particular
\begin{equation}\label{eq:corank}
           \codim_{\Phi(\V)} S(\Phi(\V))\ge d,\quad a(d)\mid q
                                      \quad(d>0),
\end{equation}
where $S(\mathcal U)$ denotes the span of singular elements in
$\mathcal U$. We only need $S(\Phi(\V))\subseteq\Phi(H)$.

\begin{proposition}\label{pr:maximum}
If $T$ has largest rank among the singular matrices in $\V$, then
$\Phi(\V)$ is a $q$-dimensional nonsingular space. Consequently
$q\in\{1,2,4,8\}$, including when $d=0$.
\end{proposition}

\begin{proof}
For any smooth curve $T(t)$ of singular matrices in $\V$ with
$T(0)=T$, we have $\Phi(T'(0))=0$. In bases reducing $T$ to an
identity block and a zero block, the Schur complement of the first
block vanishes for small $t$ by maximality of the rank. Its derivative
at zero is the lower right block of $T'(0)$. If $T=0$ the assertion
follows directly. In particular every element killing $0\ne x\in F$
belongs to $\ker\Phi$, by considering a line through $T$.

We show that $(\ker\Phi)x=W$. Choose a fixed $n$-dimensional
subspace of $\V$ on which evaluation at $x$ is bijective. For $u\in X$
let $E(t)$ be evaluation at $x+tu$ on this subspace. For small $t$
the curve
$$
                  T(t)=T-E(t)^{-1}(T(x+tu))
$$
kills $x+tu$. Its derivative is in $\ker\Phi$ and takes $x$ to
$-Tu$. This proves the assertion since the reverse inclusion follows
from the definition. If $\Phi(S)x=0$, subtract an element of
$\ker\Phi$ with value $Sx$ at $x$. The difference kills $x$, so
$\Phi(S)=0$. Thus evaluation on $\Phi(\V)$ at any nonzero $x\in F$
is bijective. We conclude that $q\le\rho(q)$, as desired.
\end{proof}

\subsection{The two evaluation kernels}

From now on take $d>0$. For $0\ne x\in X$ and $0\ne y\in Y^*$ set
$$
 H_x=\{T\in H:Tx=0\},\quad H^\vee_y=\{T\in H:T^*y=0\},
 \quad E_x=\Ann(Hx).
$$
By \eqref{eq:image}, if $y\in E_x\setminus\{0\}$ then
$H_x\subseteq H^\vee_y$. Both spaces have dimension
$\dim H-(n-d)$ by \eqref{eq:eval} and its dual, whence
\begin{equation}\label{eq:inc}
              H_x=H^\vee_y\quad(0\ne y\in E_x).
\end{equation}
Write
$$
             F_x=\bigcap_{T\in H_x}\ker T,\quad
             W_x=\sum_{T\in H_x}T(X).
$$
For $0\ne z\in F_x$ we have $H_x\subseteq H_z$ and equality
by dimension. Thus also $F_z=F_x$ and $W_z=W_x$.
Two different $F_x$ meet only at zero. Furthermore
\begin{equation}\label{eq:leaf}
       \Ann(H^*y)\subseteq F_x\quad(0\ne y\in E_x),\quad
       \dim F_x\ge d .
\end{equation}
Indeed every nonzero $z\in\Ann(H^*y)$ has $y\in E_z$ and
$H_z=H^\vee_y=H_x$. The dimension assertion follows from the
dual of \eqref{eq:eval}.

\subsection{Alternating forms at a fixed point}

Fix $x\ne0$ and abbreviate $R=Hx$. Choose a linear right inverse
$U:R\to H$ of evaluation at $x$. For $y\in E_x$ define
$$
                 A_y:X\to R^*,\quad (A_y z)(v)=y(U(v)z).
$$
The definition is independent of $U$ by \eqref{eq:inc}.
For $y\ne0$, $A_y$ is onto since its dual has image $H^*y$
of dimension $n-d$. For each $T\in H_x$ we have
\begin{equation}\label{eq:alt}
                       (A_y z)(Tz)=0\quad(z\in X).
\end{equation}
In fact $Tz\in H(x+tz)$ for $t\ne0$, and
$U(Tz)(x+tz)=Tz+tU(Tz)z$ is in the same space. Subtract and
divide by $t$. Passing to the limit gives $U(Tz)z\in Hx$.

\begin{lemma}\label{le:rank}
Every nonzero singular $T\in\V$ satisfies $a(d+1)\mid\rank T$.
\end{lemma}

\begin{proof}
Take $0\ne x\in\ker T$. For $y\in E_x$ the form
$(u,z)\mapsto(A_y z)(Tu)$ is alternating by \eqref{eq:alt}.
For $y\ne0$ its radical is exactly $\ker T$ by surjectivity of
$A_y$. On $X/\ker T$ we therefore obtain a $d$-dimensional
nonsingular space of alternating forms. Adjoining any positive
definite symmetric form preserves nonsingularity, since evaluation
on the diagonal first forces its coefficient to vanish whenever a
nonzero vector lies in the radical. This proves the divisibility.
\end{proof}

\subsection{Alternating forms on a common quotient}

We give the dimension estimate together with the equality information
used in Section~\ref{sec:herm}. For $d>0$ set $a=a(d)$.
Fix $0\ne x\in X$ and use the maps $A_y$ of
the preceding subsection. Take $0\ne y_0\in E_x$ and write $A=A_{y_0}$.
By polarization of \eqref{eq:alt} and surjectivity of $A$ we have
$\ker A\subseteq\ker T$ for every $T\in H_x$. Thus
$$
               T=K_T A,\quad K_T:R^*\to R,\quad
               \omega_T(u,v)=u(K_T v)
$$
with $\omega_T$ alternating. Choose a right inverse $P:R^*\to X$
to $A$ and set $M_y=A_y P$. Taking $z=Pu$ in \eqref{eq:alt} and
polarizing gives
\begin{equation}\label{eq:self}
                  \omega_T(M_y u,v)=\omega_T(u,M_y v).
\end{equation}
The cross term with an element of $\ker A$ shows
$A_y(\ker A)\subseteq\ker K_T$ for all $T\in H_x$. Hence
$N=\bigcap_{T\in H_x}\ker K_T$ is preserved by every $M_y$ and
$A_y z-M_y A z\in N$ for every $z$. It follows that on
$B=R^*/N$ the induced maps $M_y$ are invertible for $y\ne0$ by
surjectivity of $A_y$. If $B\ne0$, they form a $d$-dimensional
nonsingular space containing the identity. The forms $\omega_T$
descend to $B$ and still determine $T$.

Write $b=\dim B$ in this argument. Then $a\mid b$ and $b\le n-d$, hence $b\le n-a$
since $a\mid n$. The quotient map $X\to B$ induced by $A$ has
kernel $F_x$. The dual $B^*$ identifies with $W_x$ since
$\Ann N=\sum_{T\in H_x}\im K_T$ by alternation. In particular
\begin{equation}\label{eq:commonkernel}
                  \dim F_x=n-b,\quad \dim W_x=b .
\end{equation}

\subsection{Counting forms and tracking equality}

Let $\cD$ be the unital algebra on $B$ generated by the $M_y$.
Choose $v\ne0$ in $B$ if $B\ne0$ and evaluate the forms at $v$
in the first argument. The resulting functionals annihilate the
$d$-plane of vectors $M_y v$ by \eqref{eq:self}. The rank of
evaluation is therefore at most $b-d$. Its kernel consists of the
forms whose radicals contain $\cD v$, because \eqref{eq:self}
makes each radical invariant. The dimension of $\cD v$ is a
positive multiple of $a$, by restricting the nonsingular family
$M_y$. The same family remains nonsingular on any nonzero quotient
by an invariant subspace.

Pass to $B/\cD v$ and the forms in the kernel, and repeat.
Every step reduces the dimension by at least $a$. All terms
$ja-d$ for $j\ge1$ are nonnegative, so
\begin{equation}\label{eq:dimension}
        \dim H_x\le\sum_{j=1}^{b/a}(ja-d)
             \le\sum_{j=1}^{n/a-1}(ja-d),\quad
        \dim H\le\frac{n(n+a-2d)}{2a}.
\end{equation}
The last inequality uses $\dim Hx=n-d$. In case $B=0$ we have
$H_x=0$, as is also expressed by the empty sum.

This proves the upper bound and both divisibility assertions of
Theorem~\ref{th:ell}, including $T=0$ for which rank divisibility is automatic.

\subsection{Reduction to two coranks}

For the rest of the proof of Theorem~\ref{th:three} take
$H=S(\V)$ and $d=\delta(\V)$. Suppose that \eqref{eq:three} fails and take a
counterexample of smallest order $n$. Thus $d\ge4$ and $H\ne0$.
For every nonzero singular $T$ we have $q<n$, so \eqref{eq:corank} and minimality imply
that $\Phi(\V)$ contains no nonzero singular element. By transitivity
it has dimension $q$ and $q\le\rho(q)$. As $q\ge d$, this gives
$q=4$ or $8$. Lemma~\ref{le:rank} shows that $8\mid n-q$, so these
two coranks cannot occur together. We examine them separately.

\section{The obstruction in corank four}\label{sec:four}
\subsection{A constant rank space and two sphere bundles}

Assume the common corank is four. Then $d=4$ and $n\equiv4\bmod 8$.
If $H$ contained an invertible matrix $M$, then $C\oplus\R M$ would
be a five-dimensional nonsingular space by \eqref{eq:pencil},
contrary to $a(5)=8$. Thus every nonzero element of $H$ has rank
$r=n-4$, a positive multiple of eight.

Let $h=\dim H$ and $l=h-r=\dim H_x$ for each $x\ne0$. Since some
nonzero singular element kills a nonzero vector, $l\ge1$. We first
prove
\begin{equation}\label{eq:fiber}
                             l=4,\quad h=n .
\end{equation}
Consider the compact space
$$
      Z=\{(x,T)\in\Sph(X)\times\Sph(H):Tx=0\}.
$$
Projecting onto the two factors gives unit sphere bundles of vector
bundles of ranks $l$ and four, respectively. These are vector bundles
by constant rank of the corresponding evaluation maps. We use the
mod two Gysin sequence and the usual characteristic class formulas
as in \cite[Section~4.D]{Hat} and \cite{MS}. The first kernel bundle is pulled back from
$\PP(X)$ since $H_x$ depends only on the line of $x$. Its mod two
Euler class vanishes. Indeed the pullback on positive degree
cohomology to $\Sph(X)$ is zero, in top degree because the covering has two sheets. When $l=1$ the
first bundle has fiber sphere $\Sph^0$ and the same exact sequence applies. The second Euler class vanishes since $h-1\ge r>4$.
Computing the mod two Betti numbers by the two sequences gives the
identity of integer Poincar\'e polynomials
$$
          (1+t^{n-1})(1+t^{l-1})=(1+t^{h-1})(1+t^3).
$$
Since $n-1,h-1>3$, comparison in degrees zero through three
gives \eqref{eq:fiber}.

There is also a restriction on $r$ from the projective base.
Let $\lambda$ be the tautological line on $\PP(X)$. The bundle
$\cK$ with fibers $H_x$ has rank four. Evaluation gives an exact
sequence of real bundles
$$
 0\longrightarrow\cK\longrightarrow\underline{\V}
   \longrightarrow\Hom(\lambda,\underline Y)\longrightarrow0 .
$$
Here the underline denotes a trivial bundle. The kernel on $\V$ is
$H_x$ because all elements killing $x$ are singular. With
$t=w_1(\lambda)$ we obtain
\begin{equation}\label{eq:w}
               w(\cK)=(1+t)^{-n}\quad\text{in } \mathbb F_2[t]/(t^n).
\end{equation}
If $16\mid r$, then $n\equiv4\bmod16$ and the coefficient of
$t^8$ on the right is one, since $(1+t)^{16}=1+t^{16}$ and
$(1+t)^{-4}=(1+t^4)^{-1}$. This is impossible for a rank four bundle.
We have proved $16\nmid r$.

\subsection{Three commuting spaces}

Fix a nonzero $T\in H$ and choose input and output bases in which
$T=\diag(I_r,0)$. Write $F=\ker T$ and $R=T(X)$.
For $0\ne z\in F$ we have $Hz=R$ by \eqref{eq:image} and dimension.
Equation~\eqref{eq:inc}, applied with one fixed nonzero element of
$\Ann R$, shows that $H_z$ is independent of $z\in F\setminus\{0\}$.
Each of its members kills $F$ and has image in $R$. Their upper
left blocks constitute a four-dimensional nonsingular space
$\mathcal D\subset M_r(\R)$ containing $I_r$, by \eqref{eq:fiber}
and constant rank of $H\setminus\{0\}$.

Fix $x\in F\setminus\{0\}$ and a linear section $u\mapsto S(u)$ of
evaluation at $x$ onto $R=\R^r$. In the chosen coordinates write
$$
          S(u)=\begin{pmatrix} *&A_u\\ B_u&0\end{pmatrix},\quad
          P_z u=A_u z,\quad Q_y u=B_u^\tr y
          \quad (z\in F,\ y\in\Ann R).
$$
The lower right block vanishes since $HF\subseteq R$. Both $P_z$
and $Q_y$ are invertible for nonzero parameters, as the corresponding
evaluation kernels on $H$ are the same $H_x$ by \eqref{eq:inc}.
Also $P_x=I_r$. For $D\in\mathcal D\setminus\{0\}$ take the Schur
complement in $\diag(D,0)+tS(u)$, whose rank is at most $r$.
The coefficient of $t^2$ gives $B_u D^{-1} A_u=0$. Consequently
$$
                  Q_y^\tr D^{-1}P_z\text{ is skew-symmetric}
$$
by testing its quadratic form on $u$. Fix $0\ne y_0\in\Ann R$.
Then $J=Q_{y_0}^\tr$ is invertible and skew-symmetric, by taking
$D=P_x=I_r$. Let $M_y=J^{-1}Q_y^\tr$. Every product
$M_yD^{-1}P_z$ is self-adjoint for the alternating form with
matrix $J$. Each family contains the identity, by taking $y=y_0$, $D=I$
and $z=x$, respectively. Thus each single
factor and each ordered product of two factors from different
families are self-adjoint. Taking adjoints proves that the factors
commute across families. Commuting with $D^{-1}$ is equivalent to
commuting with $D$. This gives three four-dimensional nonsingular
spaces, $\{M_y\}$, $\mathcal D$ and $\{P_z\}$, commuting pairwise
across spaces.

\subsection{A divisibility lemma}

\begin{lemma}\label{le:triple}
Let $D_1,D_2,D_3$ be four-dimensional nonsingular subspaces of
$M_r(\R)$, each containing the identity. If every member of $D_i$
commutes with every member of $D_j$ for $i\ne j$, then $16\mid r$.
\end{lemma}

\begin{proof}
Let $A_i$ be the unital real algebra generated by $D_i$. The
commutation hypothesis makes $\R^r$ a module over
$A_1\otimes_{\R} A_2\otimes_{\R} A_3$. Consider a real simple
factor $U$ of a composition series and a complex simple submodule
$W$ of its complexification. For the complexified algebras,
\begin{equation}\label{eq:tensorproduct}
                        W=W_1\otimes_\C W_2\otimes_\C W_3
\end{equation}
with each $W_i$ simple. This is the finite-dimensional tensor
product theorem for irreducible representations over an algebraically
closed field~\cite{Etingof}. For instance, the radical of each factor
tensored with the other two algebras is a nilpotent ideal and so
annihilates $W$. The assertion then follows by decomposing the
semisimple quotients into full matrix algebras.

Write $m_i=\dim_\C W_i$. Each nonzero element of $D_i$ still acts
invertibly on $W_i$, since its inverse is a polynomial in it.
On the underlying real space this implies $4\mid 2m_i$ by the
vector field bound. Thus $8\mid\dim_\C W$. Complex conjugation on
$U\otimes_\R\C$ takes $W$ to a simple submodule $\overline W$.
Their sum is the full complexification since it descends to a
nonzero real submodule. If the summands are distinct they intersect
in zero, and $\dim_\R U=2\dim_\C W$ is a multiple of sixteen.

Otherwise $W$ has a real structure. We show that some $m_i$ must be
divisible by four. Assume to the contrary that each $m_i$ is two
modulo four. Each $W_i$ is isomorphic to its conjugate representation,
since restriction of \eqref{eq:tensorproduct} to the $i$th algebra is a sum
of copies of $W_i$ and $W$ has a real structure. Choose an invertible
antilinear map $J_i$ commuting with the real algebra $A_i$.
By Schur's lemma $J_i^2$ is a scalar, and it is real since $J_i$
commutes with $J_i^2$. A positive scalar would give, after normalization,
a real form of real dimension $m_i$ carrying $D_i$. This contradicts
$4\nmid m_i$. Normalize instead so that $J_i^2=-I$.
The tensor product of the three antilinear maps is antilinear and
squares to $-I$. Every invertible antilinear intertwiner on $W$
differs from it by a complex scalar by Schur's lemma. Its square is
therefore a negative real multiple of the identity, contradicting the
real structure. This proves $16\mid\dim_\R U$ also in the second case.
Summing over the real composition factors proves the lemma.
\end{proof}

The lemma contradicts \eqref{eq:w} for the three spaces just constructed.
This excludes corank four.

\section{The obstruction in corank eight}\label{sec:eight}
\subsection{Common kernels inside a singular kernel}

In the remaining case of the minimal counterexample we have
$4\le d\le8$, every nonzero singular matrix has corank eight
and $n\ge16$. Each $H_x$ contains a nonzero element, by constancy
of its dimension. Fix a nonzero singular $T$, let $F=\ker T$,
$W=T(X)$ and use the compression $\Phi$ of Section~\ref{sec:local}.
The compressed space is nonsingular of dimension eight.
For every $0\ne x\in F$, the common kernel $F_x$ is contained in $F$
and has dimension at least $d$ by \eqref{eq:leaf}. If one of these
subspaces has dimension greater than four, it meets every other such
subspace nontrivially. They are then all equal to $F$. The only other
possibility is $d=4$ and all $F_x$ in $F$ have dimension four.

In the latter case $\Ann(H^*y)=F_x$ for every $0\ne y\in E_x$
by equality of dimensions in \eqref{eq:leaf}. Thus for every
$0\ne z\in F_x$ we have $Hz=Hx$. Let $D=\Phi(H)$, of dimension
four. Identify $Y/W$ with $F$ by a nonzero member of $D$ so that
$I\in D$. We have $Dz=Dx$ for every such $z$, and hence
$F_x=Dx$ by inclusion and dimension. It follows that $Dx$ is
$D$-invariant for each $x\in F\setminus\{0\}$.

Choose $U=Dx$ and $V=Dz$ with $z\notin U$. Then $F=U\oplus V$.
For $0\ne u\in U$, $0\ne v\in V$, the invariant plane $D(u+v)$
projects bijectively onto each of $U,V$, since a nonzero element of
$D$ is invertible on both. Hence this plane is the graph of an
isomorphism intertwining all members of $D$ on the two summands.
After identifying the summands, $D$ consists of matrices
$\diag(L,L)$ with $L$ in a four-dimensional nonsingular space on
$\R^4$. The next lemma shows that this is impossible in the
eight-dimensional nonsingular space $\Phi(\V)$.

\subsection{A repeated four-dimensional block}

\begin{lemma}\label{le:double}
Let $L:\R^4\to M_4(\R)$ be linear, with $L(t)$ invertible for
$t\ne0$ and the identity in its image. No nonsingular space on
$\R^8$ of dimension greater than four contains all
$\diag(L(t),L(t))$.
\end{lemma}

\begin{proof}
A fifth independent parameter would extend the map
$t\mapsto\diag(L(t),L(t))$ from $\Sph^3$ over a hemisphere in
$\Sph^4$ with values in $\mathrm{GL}_8^+(\R)$. By polar decomposition
we may replace $L$ on the sphere by a map $R:\Sph^3\to SO(4)$.
For a fixed unit vector $v$ the normalized evaluation
$L(t)v/|L(t)v|$ has degree $\pm1$, since $t\mapsto L(t)v$ is a
linear isomorphism. Hence $R(t)v$ has this degree too.

Identify $\R^4$ with $\HH$ and take $v=1$. Lift $R$ through the
unit quaternion double cover of $SO(4)$ to maps $a,b:\Sph^3\to\Sph^3$,
so $R(t)z=a(t)z b(t)^{-1}$. The covering follows from the action
of the two unit quaternion groups, whose kernel is the simultaneous
sign and whose image has dimension six. The lift exists by simple
connectivity. Multiplication on $\Sph^3$ pulls a top class back to
the sum of the two top classes, as seen by restriction to each factor.
Thus $\deg a-\deg b=\pm1$, so $\deg a+\deg b$ is odd.

On $\mathrm{GL}_j^+(\R)$ let $\theta=g^{-1}dg$ and
$\Omega_j=\Tr(\theta\wedge\theta\wedge\theta)$. This form is closed
by $d\theta=-\theta\wedge\theta$ and graded cyclicity, since
$\Tr(\theta\wedge\theta\wedge\theta\wedge\theta)=0$. Under the double cover the two
factor restrictions of $\Omega_4$ agree. Indeed the two actions
$z\mapsto qz$ and $z\mapsto zq^{-1}$ are conjugate by quaternionic
conjugation. The first restriction is a left-invariant volume form.
On the tangent vectors $i,j,k$ at the identity its value is $-24$,
by the alternating sum of the six traces of products of left
multiplications. Denote its nonzero integral by $c$.
By the K\"unneth formula and additivity of trace on diagonal blocks,
$$
            \int_{\Sph^3}\diag(R,R)^*\Omega_8
                          =2c(\deg a+\deg b)\ne0 .
$$
This contradicts the extension over the hemisphere.
\end{proof}

\subsection{An eight-plane bundle}

It follows that $F_z=F$ for every nonzero $z$ in the kernel $F$ of a
nonzero singular $T$. Also $W_z=T(X)$, since $T\in H_z$ and
\eqref{eq:commonkernel} gives $\dim W_z=n-8$. Every nonzero $x$ belongs
to such a kernel, since $\dim H_x$ is a positive constant.

Consider the compact space
$$
               B=\{F_x:x\in\Sph(X)\}\subset\Gr_8(X).
$$
The maps $x\mapsto H_x,F_x,W_x$ are smooth by constant rank.
For $F_x,W_x$ one may take a local frame of $H_x$ and use the
common kernel and the sum of the images of the frame. One can also see directly that $B$
is a smooth manifold. Near $F_0\in B$, write each plane as the graph
of $D:F_0\to F_0^\perp$ and fix $0\ne x_0\in F_0$. A chart is given by
$F\mapsto D x_0$, with inverse $v\mapsto F_{x_0+v}$ for small
$v\in F_0^\perp$. Indeed each nonzero vector belongs to exactly one of
the planes. The inverse is smooth by constant rank and the graph chart,
so the transition functions are smooth. The subspaces $W_x$ define a continuous
bundle over $B$, since they depend only on $F_x$ and the map from
the compact sphere to $B$ is a quotient map.

Let $\cF$ be the tautological real eight-plane bundle on $B$.
Its unit sphere bundle is homeomorphic to $\Sph^{n-1}$ by
$(F,x)\mapsto x$, with inverse $x\mapsto(F_x,x)$. Normalize $C$
to contain $I$. For each $0\ne L\in C$ the maps
$$
               F_x\xrightarrow{\ L\ }X\longrightarrow X/W_x
$$
are isomorphisms by \eqref{eq:eval}. Use the isomorphism for $I$
to identify the quotient bundle with $\cF$. Any $L$ independent of
$I$ then induces a bundle endomorphism with no real eigenvalue, since
$L-tI$ gives an isomorphism for every real $t$. This gives a complex
structure on $\cF$. On the complexification act by $i$ on generalized
eigenspaces in the upper half-plane and by $-i$ on those in the lower
half-plane. The spectral projections are continuous by local contour
integration and the resulting operator commutes with conjugation.

Use coefficients in $\mathbb F_3$. The Gysin sequence for the
oriented sphere bundle and $n\ge16$ give
$$
          H^j(B;\mathbb F_3)=0\quad(0<j<8),\quad
          H^8(B;\mathbb F_3)=\mathbb F_3\,e(\cF),
$$
where multiplication by the Euler class is an isomorphism from
degree zero to degree eight. In the complex orientation this class
is $c_4$, while $c_1,c_2,c_3$ vanish. Let $z_i$ be the formal Chern
roots and $p_l=\sum_i z_i^l$. The first Steenrod reduced power
satisfies $\mathcal P^1 z_i=z_i^3$ on degree two classes. The
splitting principle, Cartan formula and Newton identities give
\begin{equation}\label{eq:steenrod}
 0=\mathcal P^1 c_2=\sum_{i\ne j}z_i^3z_j
       =c_1p_3-p_4=c_2p_2-c_3p_1+4c_4\ne0 .
\end{equation}
Here we use naturality, the Cartan formula and the power formula in
\cite[Section~4.L]{Hat}, together with the Chern class identities in
\cite{MS}. The contradiction rules out corank eight and
proves \eqref{eq:three}.

\subsection{Attainment and possible orders}

Recall that $H=S(\V)$ here. If $H=0$, every nonzero evaluation is a bijection from $\V$ to $Y$.
Then $d=n=\dim\V$ and $n\le\rho(n)$ gives $n=1,2,4,8$. These spaces
exist by left multiplication in the normed division algebras~\cite{Baez}.
When $H\ne0$ and $d>0$, take a nonzero singular $T$. By
\eqref{eq:corank} and Lemma~\ref{le:rank},
$$
               a(d)\mid n,\quad n\ge a(d)+a(d+1).
$$
Combined with \eqref{eq:three} and \eqref{eq:dimension} this yields
the restrictions and upper bounds in Theorem~\ref{th:three}.

For $d=1$ take all real skew-symmetric matrices and adjoin the
identity. For $d=2$ use $\C^m$ with $n=2m$, take all complex
skew-symmetric matrices and adjoin the real space of maps
$z\mapsto\lambda\bar z$, $\lambda\in\C$. In either case the skew
matrices have value space $\ker z^\tr$ at $z\ne0$ over the corresponding
field. Indeed if $z^\tr w=0$ and $c^\tr z=1$ then
$(wc^\tr-cw^\tr)z=w$. The added maps fill the quotient and have
nonzero value there for every nonzero parameter. Thus the full space
is transitive, and the skew matrices are exactly the span of the
singular elements since elementary skew matrices have rank two over
the field and the field dimension of the input is at least three.
Replacing the added maps by any real $d$-plane gives an admissible
complement precisely when its evaluation maps isomorphically onto the
quotient by $\ker z^\tr$ at each $z\ne0$. This proves the two criteria
stated after Theorem~\ref{th:ell}. The real dimensions of the skew spaces are $n(n-1)/2$ and $m(m-1)$, respectively.

For $d=3$ take $X=Y=\HH^m$ with $m\ge2$, using column vectors in a
right quaternionic space. A Hermitian matrix gives $x^*Ax\in\R$.
Conversely, for $x\ne0$ and $x^*w$ real, the Hermitian matrix
$$
           A=\frac{wx^*+xw^*}{|x|^2}
                     -\frac{x(x^*w)x^*}{|x|^4}
$$
takes $x$ to $w$. This proves the complement criterion
\eqref{eq:imag}. One choice is right multiplication by all purely
imaginary quaternions. The Hermitian matrices have real dimension
$m+4\binom m2=m(2m-1)$ and are spanned by $uu^*$. To see the latter,
use single coordinate vectors and then $e_i+e_j q$ with $q\in\HH$,
subtracting the diagonal terms. The nonzero generators have real rank
four, hence are singular for $m\ge2$. Thus $H$ is the stated space.
The alternative realization $x\mapsto(Ax)k$ with complement
$x\mapsto xq$, $q\in\spn_{\R}(1,i,j)$, follows by multiplying all output
vectors on the right by the quaternion unit $k$. These constructions prove
Theorem~\ref{th:three} and sufficiency in Theorem~\ref{th:ell}.

\section{The extremal transitive spaces}\label{sec:herm}
\subsection{Common kernels in the equality case}

Assume equality in \eqref{eq:ell} with $(d,n)$ in the table of
Theorem~\ref{th:three}. We again allow $S(\V)\subseteq H$. Here
$a=a(d)$ is $1,2$ or $4$, and $m=n/a$. Set $\epsilon=a-d$, so
$\epsilon=0$ in the first two cases and $\epsilon=1$ in the last.
The dimension bound at order $al$ is
$$
                         f(l)=a\binom l2+\epsilon l.
$$
We have $m\ge3$ if $\epsilon=0$ and $m\ge2$ otherwise.
Fix $0\ne x\in X$. In \eqref{eq:dimension} the term $(m-1)a-d$
is positive, so $b=n-a$. In particular
$$
                  \dim F_x=a,\quad \dim W_x=n-a.
$$
Identify $B$ with $X/F_x$ and $B^*$ with $W_x$ as in
\eqref{eq:commonkernel}. We use the same identification for all further
choices of vectors with this fixed $x$. In the count leading to
\eqref{eq:dimension} the first evaluation has rank $b-d$ at \emph{every}
nonzero vector, since a loss there cannot be recovered later.

We will show that if $z\notin F_x$, the image of $F_z$ in $B$ is the
cyclic subspace $\cD(z+F_x)$, and that
\begin{equation}\label{eq:intersections}
 W_x\cap W_z=\Ann_{B^*}((F_z+F_x)/F_x).
\end{equation}
First note that $\Ann W_x$ and $\Ann W_z$ meet only at zero. If $y\ne0$
annihilated both, then $H_x,H_z$ would both lie in $H^\vee_y$ and all
three dimensions would agree. This would imply $z\in F_x$. Thus
$\dim(W_x\cap W_z)=n-2a$.

Consider first $\epsilon=0$. Then $W_x=Hx$, and $B=R^*$ in the
notation of Section~\ref{sec:local}. For $d=1$ we have all real
alternating forms on $B$ by dimension. For $d=2$ the family of $M_y$
is spanned by $I,M$ with $M$ having no real eigenvalue. For every $v\ne0$
the functionals $\omega_T(v,\cdot)$ fill $\Ann\{v,Mv\}$ by the equality
of ranks. The operator $M^2$ is self-adjoint for each form, whence
$$
             \omega_T(v,M^2v)=0,\quad M^2v\in\spn(v,Mv).
$$
It follows that the minimal polynomial of $M$ has degree two.
Indeed there is a vector with this minimal polynomial, since the kernels
of all proper monic divisors evaluated at $M$ form a finite collection
of proper subspaces. The polynomial has no real root, so a real shift
and rescaling gives a complex structure $J$ on $B$. Every $\omega_T$
is the real part of the complex alternating form
$$
           (u,v)\longmapsto\omega_T(u,v)-i\omega_T(Ju,v)
$$
by \eqref{eq:self}. All such forms occur, since their real dimension is
$2\binom{m-1}{2}=f(m-1)=\dim H_x$.

Write $\mathbb K=\R$ or $\C$ accordingly, identifying the complex dual
with the real dual by taking real parts. For $z\notin F_x$, the space
$H_x z$ is the annihilator of the $\mathbb K$-line through $z+F_x$.
Indeed, extend this vector to a basis and prescribe the corresponding
column of an alternating matrix. Since $H_x z\subseteq W_x\cap W_z$,
the dimensions give equality. Replacing $z$ by any nonzero vector of
$F_z$ gives the same intersection. Its annihilator is exactly that line.
The projection of $F_z$ has real dimension $a$, so it fills the line,
which is also the cyclic subspace. This proves \eqref{eq:intersections}
when $\epsilon=0$.

For $\epsilon=1$, all summands $4j-3$ in \eqref{eq:dimension} are positive.
Consequently every cyclic subspace generated at any stage of the count
has dimension four. A larger one would skip a positive summand. If $U$
has been generated in this way and $\dim(B/U)=4l$, the forms whose
radicals contain $U$ have dimension
\begin{equation}\label{eq:residual}
                           f(l)=l(2l-1).
\end{equation}
Their common radical in $B/U$ is zero, since evaluation has rank
$4l-3$ at each nonzero vector if $l>0$. This also holds for $l=0$.
Thus in $X$ the common kernel of the remaining operators is the
preimage of $U$, and the sum of their images is $\Ann_{B^*} U$.
Take $U=\cD(z+F_x)$. The remaining operators form $H_x\cap H_z$,
whose common kernel therefore has dimension eight. It contains the
direct sum $F_x\oplus F_z$ and so equals that sum. The sum of the
images has dimension $n-8$ and lies in $W_x\cap W_z$. This proves
both assertions also in this case.

\subsection{A simultaneous decomposition}

Choose $x_1\ne0$ and then choose $x_i$ successively outside the sum
of the previous $F_{x_j}$. To justify the construction use $B=X/F_{x_1}$.
The images of the other $F_{x_i}$ are cyclic subspaces of dimension $a$.
On passing to the quotient by those already chosen, the next cyclic
subspace still has dimension $a$. For $\epsilon=0$ it is a line over
$\mathbb K$, and for $\epsilon=1$ this follows from the count above.
Hence the sum is direct. Writing $F_i=F_{x_i}$ and $W_i=W_{x_i}$, we obtain
$$
                             X=\bigoplus_{i=1}^m F_i .
$$
Let $H_I=\bigcap_{i\in I}H_{x_i}$ for $I\subseteq\{1,\ldots,m\}$, with
$H_\varnothing=H$. For any nonempty $I$ start with $i\in I$ and take
$B=X/F_i$. The projections of the other $F_j$, $j\in I$, are independent
cyclic subspaces of dimension $a$. The condition of killing $x_j$ is
exactly that the radical contain this projected subspace, by
\eqref{eq:self}. For $\epsilon=0$ the remaining forms are all alternating
forms over $\mathbb K$ on the quotient. For $\epsilon=1$ apply
\eqref{eq:residual}. Together with \eqref{eq:intersections} this yields
\begin{equation}\label{eq:blocks}
 \dim H_I=f(m-|I|),\quad
 \dim\bigcap_{j\in I}W_j=a(m-|I|).
\end{equation}
For the second identity, inside $W_i=B^*$ the intersection is the
annihilator of the sum of the projected subspaces. We obtain
$$
 Y_i=\bigcap_{j\ne i}W_j,\quad Y=\bigoplus_i Y_i,\quad
                         W_i=\bigoplus_{j\ne i}Y_j .
$$
Indeed each $Y_i$ has dimension $a$, meets $W_i$ trivially and is
contained in every other $W_j$.

For $0\ne v\in F_i$, we have $H_v=H_{x_i}$ and $W_i\subseteq Hv$.
If $\epsilon=0$, then $Hv=W_i$, so all diagonal blocks of
$H$ vanish. If $\epsilon=1$, the space killing every other input block
has dimension one by \eqref{eq:blocks}. Its generator induces an
isomorphism $F_i\to Y_i$ by the common kernel computation following
\eqref{eq:residual}. Identify these two spaces by that map. Then
$Hv=W_i\oplus\R v$ by dimension. The diagonal blocks are scalar,
since they preserve each real line. The diagonal scalars vary independently.

For distinct $i,j$, the subspace killing all other input blocks has
dimension $f(2)=a+2\epsilon$ and has image in $Y_i\oplus Y_j$.
Indeed, killing $F_k$ forces the image into $W_k$ by definition.
For $m=2$ this subspace is all of $H$. After removing any diagonal
terms, we have an $a$-dimensional family of pairs, written for $i<j$ as
\begin{equation}\label{eq:pair}
 \begin{pmatrix}0&A_{ij}(w)\\ B_{ji}(w)&0\end{pmatrix},\quad w\in\R^a ,
\end{equation}
with linear dependence on $w$. Their positions for different pairs
are disjoint. Since $a\binom m2+\epsilon m=\dim H$, the pairs and
diagonal terms give all of $H$. Evaluation at $0\ne v\in F_i$
fills the $j$th row space $Y_j$ and only this pair contributes to it.
Thus $w\mapsto B_{ji}(w)v$ is an isomorphism, as is
$w\mapsto A_{ij}(w)u$ for $0\ne u\in F_j$. In particular both blocks
are invertible for each nonzero parameter.

\subsection{Alternating forms from triples of blocks}

Suppose $m\ge3$. We show that there is a nonsingular $d$-dimensional
space of maps $P:Y\to X^*$ such that $PT$ is skew-symmetric for every
$T\in H$. Choose coordinates on each block. At a vertex $(i,v)$ with
$0\ne v\in F_i$ consider the covectors on $Y_i$ annihilating the diagonal
values at $v$. Their space is $Y_i^*$ if $\epsilon=0$ and $\Ann v$
otherwise. In either case its dimension is $d$. For vertices $(i,v),(j,u)$
in different blocks impose
\begin{equation}\label{eq:transfer}
 \phi_i(A_{ij}(w)u)+\phi_j(B_{ji}(w)v)=0\quad\text{for every }w
\end{equation}
using $i<j$. The solutions are precisely the restrictions to these two
rows of the annihilator of $H(v+u)$. Indeed all other rows occur
independently by the pairs involving $i$ and an outside index.
Thus the solution space has dimension $d$. Either covector determines
the other by the two evaluation isomorphisms above. This gives an
isomorphism between the two covector spaces, with the reverse edge
giving its inverse.

For three vertices in distinct blocks the three simultaneous pair
conditions again give a space of dimension $d$. They express annihilation
of the value space at the sum of the three vectors, with all outside rows
filled independently. Projection to any one covector is injective and
hence bijective. The isomorphisms therefore compose to the identity
around every triangle. They give a consistent identification along
arbitrary paths. In fact, a cycle with a chord splits into shorter
cycles. A simple cycle of length at least five has a chord, since
otherwise its third and fourth vertices would both be in the block
of its first vertex. A chordless quadrilateral uses two blocks and
splits into four triangles on adjoining any vertex in a third block.

Start with an arbitrary covector at a fixed vertex and write
$\phi_i(v)$ for its image at $(i,v)$. This is linear in $v$ after
extension by zero. Indeed, fix a vertex in a different block.
In \eqref{eq:transfer} the evaluation in $w$ at the fixed vertex is
an isomorphism independent of $v$, and the other term is linear in $v$.
Write $\phi_i(v)(z)=v^\tr P_i z$ and let $P$ be the block diagonal
matrix with blocks $P_i$. For each $T\in H$ the diagonal and pair
conditions give $x^\tr PTx=0$ for all $x$, including vectors with
zero components. Thus $PT$ is skew-symmetric. For a nonzero initial
covector each $\phi_i(v)$ is nonzero for $v\ne0$, so all $P_i$
are invertible. The construction is linear and injective in the
initial covector, giving the required space of $P$.

\subsection{The real and complex cases}

When $\epsilon=0$ we always have $m\ge3$. Use one of the isomorphisms
$P$ to identify $Y$ with $X^*$. If $d=1$, dimension already gives the
whole space of real skew-symmetric matrices. If $d=2$, choose another
independent $P'$ and set $M=(P'P^{-1})^\tr$. It has no real eigenvalue
by nonsingularity of the parameter space.
For $K=PT$ the two skew-symmetry conditions give $M^\tr K=KM$.
Write $\omega_K(u,v)=u^\tr Kv$. At every nonzero $v$ the functionals
$\omega_K(v,\cdot)$ span a space of dimension $n-2$ and annihilate $v,Mv$. They also
annihilate $M^2v$ by self-adjointness. The minimal polynomial argument
at the start of this section gives a single complex structure $J$ on $X$,
and the forms are real parts of complex alternating forms on $X$.
Their dimension $m(m-1)$ gives all such forms. Identifying $X^*$ with
the complex dual by real parts gives exactly the second space in
\eqref{eq:herm}. In particular the planes $F_x$ are the complex lines
and the map taking a line to the annihilator of $Hx$ is induced by a
complex-linear isomorphism to the dual in these coordinates.

\subsection{The quaternionic case}

Now $d=3$. We first study a pair \eqref{eq:pair}, suppressing its indices.
For arbitrary $0\ne v\in F_i$ and $0\ne u\in F_j$, evaluation of
the six-dimensional subspace supported on rows and columns $i,j$
at $(v,u)$ has rank five.
Indeed the remaining rows are filled independently by the other
off-diagonal spaces and contribute $n-8$ of the total $n-3$
dimensions. Fix $w\ne0$ and take $u=B(w)v$. A nonzero matrix with
diagonal scalars $s,t$ and
parameter $w'$ kills $(v,u)$. We must have $w'\ne0$.
The second equation $B(w')v=-tu$ forces $w'=-tw$ with $t\ne0$.
The first gives $A(w)B(w)v\in\R v$ for every $v$, so
\begin{equation}\label{eq:q}
                         A(w)B(w)=q(w)I .
\end{equation}
Here $q(w)=\Tr(A(w)B(w))/4$ is a quadratic form, definite since the
product is invertible for every $w\ne0$.

Choose $w_0\ne0$ and identify the two blocks by $A(w_0)$. Then
$A(w_0)=I$ and $B(w_0)=cI$ for $c=q(w_0)\ne0$.
Define the inner product on the parameter space by $|w|^2=q(w)/c$.
Writing $B'=B/c$, polarize
$A(w)B'(w)=|w|^2 I$ against $w_0$. This gives $B'(w)=-A(w)$
on $w_0^\perp$. Hence $A(w)^2=-|w|^2 I$ there. The three
matrices $J_1,J_2,J_3$ obtained from an orthonormal basis of this
complement anticommute and square to $-I$. The first two define a
left quaternionic action. Every nonzero vector generates the real
four-space under this action since nonzero quaternions are invertible.
Now $J_1J_2J_3$ commutes with the action and squares to $I$, so
its eigenspaces are invariant and it is $\pm I$. We can therefore
choose coordinates in which
\begin{equation}\label{eq:quat}
                  A=L_a,\quad B=cL_{\bar a},\quad a\in\HH ,
\end{equation}
where $L_a$ denotes left multiplication. For $m=2$, dividing
the second output row by $c$ gives precisely the Hermitian model.
This settles the only case with fewer than three blocks.

Suppose $m\ge3$. First choose coordinates on blocks one and two
as in \eqref{eq:quat}. For every $j>2$ identify the $j$th block with
the first by one invertible upper block $A_{1j}(w_0)$. Use the same
coordinates in the input and output of each block. The pair $(1,j)$
then contains $(I,c_j I)$ for $c_j\ne0$ by \eqref{eq:q}, writing
$c_2=c$ and $c_1=1$. It remains to show that all pairs use the same
quaternionic multiplication.

In these coordinates apply the construction of \eqref{eq:transfer}
with initial vertex $(1,1)$. Each $P_i$ is skew-symmetric because
$\phi_i(v)(v)=0$ for all $v$. Thus the pair conditions become
\begin{equation}\label{eq:adj}
            P_i A_{ij}=B_{ji}^\tr P_j,\quad P_j=P_1/c_j ,
\end{equation}
where the second identity follows using the special pair $(I,c_jI)$.

Applying \eqref{eq:adj} to blocks one and two and using
$L_a^\tr=L_{\bar a}$ shows that $P_1$ commutes with every left
multiplication. Thus $P_1$ is right multiplication by $P_1(1)$,
which is purely imaginary by skew symmetry. As the starting
covector varies, these matrices exhaust the three-dimensional space
of purely imaginary right multiplications. Indeed the starting
covector is recovered from $P_1$ by evaluation at $1$.

With $P=P_1$, formula~\eqref{eq:adj} gives
$P A_{ij}=(c_i/c_j)B_{ji}^\tr P$. Comparing any two nonzero
choices $P,P'$ shows that $A_{ij}$ commutes with $P^{-1}P'$.
Such products include right multiplication by each imaginary
quaternion unit, up to sign. Thus $A_{ij}$ is a left multiplication
and $B_{ji}=(c_j/c_i) A_{ij}^\tr$. Every left multiplication occurs
since the space of upper blocks has dimension four. Dividing each
output row $j$ by $c_j$ leaves arbitrary real diagonal entries and
makes the off-diagonal pairs conjugate transposes. Their parameters
are independent by the dimension count following \eqref{eq:pair}.
This gives the third space in \eqref{eq:herm}. The spanning arguments
for the three models show that equality forces $H=S(\V)$ even if
\eqref{eq:pencil} was initially imposed only with $H\supseteq S(\V)$.
This completes Theorem~\ref{th:ell}.

\medskip
\Needspace{9\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}